\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks,linkcolor={blue!45!black},citecolor={blue!45!black},urlcolor={blue!45!black},pdfdisplaydoctitle]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book I, Tome A: Through the Trenches of the Elements},
  pdfauthor={Claude Opus 5.5 (Anthropic), effort max}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\aI}{\mathfrak a}
\newcommand{\m}{\mathfrak m}
\newcommand{\pp}{\mathfrak p}
\newcommand{\qq}{\mathfrak q}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Int}{Int}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\cd}{cd}
\DeclareMathOperator{\hd}{hd}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\IAid}{2612.03030v2}
\newcommand{\IA}{\hyperlink{bookIA}{I.A}}

\makeatletter
\newcommand{\tn}[1]{\@ifundefined{tn@#1}{\PackageError{iarefs}{Book I.A label #1 is not defined}{}}{\csname tn@#1\endcsname}}
\newcommand{\tp}[1]{\@ifundefined{tp@#1}{\PackageError{iarefs}{Book I.A label #1 is not defined}{}}{\csname tp@#1\endcsname}}
\makeatother
\makeatletter
\@namedef{tn@c2intfield:classification}{12.1}\@namedef{tp@c2intfield:classification}{567}
\@namedef{tn@c2pd:absolute-topos}{8.22}\@namedef{tp@c2pd:absolute-topos}{408}
\@namedef{tn@c2pdaux:sharp}{8.33}\@namedef{tp@c2pdaux:sharp}{418}
\@namedef{tn@c2projlim:main}{1.29}\@namedef{tp@c2projlim:main}{30}
\@namedef{tn@c2scalar:full-relative-comparison}{13.11}\@namedef{tp@c2scalar:full-relative-comparison}{582}
\@namedef{tn@c2scalar:intersection-corrected}{13.43}\@namedef{tp@c2scalar:intersection-corrected}{604}
\@namedef{tn@c2scalar:intersection-counterexample}{13.42}\@namedef{tp@c2scalar:intersection-counterexample}{604}
\@namedef{tn@c4agbasic24:520}{3.103}\@namedef{tp@c4agbasic24:520}{110}
\@namedef{tn@c4agbasic24:530}{3.113}\@namedef{tp@c4agbasic24:530}{117}
\@namedef{tn@c4agbasic25:547}{3.130}\@namedef{tp@c4agbasic25:547}{129}
\@namedef{tn@c5agbasic28:590}{1.4}\@namedef{tp@c5agbasic28:590}{5}
\@namedef{tn@c5agbasic29:603}{1.10}\@namedef{tp@c5agbasic29:603}{10}
\@namedef{tn@c5agbasic32:646}{14.27}\@namedef{tp@c5agbasic32:646}{629}
\@namedef{tn@c5agbasic32:647}{14.28}\@namedef{tp@c5agbasic32:647}{632}
\@namedef{tn@c5agbasic33:687}{8.66}\@namedef{tp@c5agbasic33:687}{451}
\@namedef{tn@c6cohen:arbitrary-ideal}{7.15}\@namedef{tp@c6cohen:arbitrary-ideal}{363}
\@namedef{tn@c6diag:alpha-pinched}{8.67}\@namedef{tp@c6diag:alpha-pinched}{453}
\@namedef{tn@c6int:analytic-free}{13.23}\@namedef{tp@c6int:analytic-free}{588}
\@namedef{tn@c6int:classification}{13.28}\@namedef{tp@c6int:classification}{592}
\@namedef{tn@c6int:quadratic-orders}{13.30}\@namedef{tp@c6int:quadratic-orders}{594}
\@namedef{tn@cor:deligne-direct-prozero}{1.2}\@namedef{tp@cor:deligne-direct-prozero}{2}
\@namedef{tn@fresh-abd-theorem-images}{8.43}\@namedef{tp@fresh-abd-theorem-images}{432}
\@namedef{tn@prop:valuation-inertia-repair}{11.2}\@namedef{tp@prop:valuation-inertia-repair}{497}
\@namedef{tn@proposition-d11-dense-relations}{1.25}\@namedef{tp@proposition-d11-dense-relations}{21}
\@namedef{tn@theorem-characteristic-zero-power-series-obstruction}{7.85}\@namedef{tp@theorem-characteristic-zero-power-series-obstruction}{388}
\@namedef{tn@theorem-deligne-artinian}{7.1}\@namedef{tp@theorem-deligne-artinian}{349}
\@namedef{tn@theorem-deligne-fields}{1.3}\@namedef{tp@theorem-deligne-fields}{3}
\@namedef{tn@theorem-deligne-tor}{1.1}\@namedef{tp@theorem-deligne-tor}{1}
\@namedef{tn@theorem-fixed-order-natural-bundles}{6.27}\@namedef{tp@theorem-fixed-order-natural-bundles}{321}
\@namedef{tn@theorem-formal-locality-finite-order}{6.29}\@namedef{tp@theorem-formal-locality-finite-order}{322}
\@namedef{tn@theorem-natural-module-weight}{6.30}\@namedef{tp@theorem-natural-module-weight}{322}
\@namedef{tn@theorem-noetherian-henselian-comparison}{5.1}\@namedef{tp@theorem-noetherian-henselian-comparison}{267}
\@namedef{tn@theorem-positive-characteristic-power-series-criterion}{7.86}\@namedef{tp@theorem-positive-characteristic-power-series-criterion}{389}
\@namedef{tn@theorem-torsion-comparison-counterexample}{5.3}\@namedef{tp@theorem-torsion-comparison-counterexample}{268}
\@namedef{tn@theorem-uniform-adic-presentations}{1.20}\@namedef{tp@theorem-uniform-adic-presentations}{15}
\@namedef{tn@thm-vsd-brieskorn}{9.3}\@namedef{tp@thm-vsd-brieskorn}{457}
\@namedef{tn@thm-vsd-pair}{9.2}\@namedef{tp@thm-vsd-pair}{457}
\@namedef{tn@thm:c2q27:derived-lower-shriek}{8.9}\@namedef{tp@thm:c2q27:derived-lower-shriek}{399}
\@namedef{tn@thm:meromorphic-realization}{4.1}\@namedef{tp@thm:meromorphic-realization}{262}
\@namedef{tn@thm:meromorphic-support}{4.2}\@namedef{tp@thm:meromorphic-support}{263}
\@namedef{tn@thm:network-failure}{2.6}\@namedef{tp@thm:network-failure}{34}
\@namedef{tn@thm:network-reconstruction}{2.4}\@namedef{tp@thm:network-reconstruction}{33}
\@namedef{tn@thm:network-source}{2.5}\@namedef{tp@thm:network-source}{34}
\@namedef{tn@thm:network-uniqueness-failure}{2.7}\@namedef{tp@thm:network-uniqueness-failure}{35}
\makeatother

\begin{document}
\thispagestyle{plain}
\begin{center}
{\large Companion to\par}
\vspace{4pt}
{\LARGE\bfseries The algebraic geometry of Alexander Grothendieck\\ and its development. Book~I, Tome~A:\\ Through the Trenches of the Elements\par}
\vspace{6pt}
{\large Schemes, descent, representable functors, duality and \'etale cohomology after EGA~IV\par}
\vspace{8pt}
{\normalsize AI-created by Claude Opus~5.5 (Anthropic), effort max, from Book~I, Tome~A,\\
AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode. No human has checked the mathematics.\par}
\vspace{4pt}
{\small 17 December 2026\par}
\end{center}

\begin{abstract}
\noindent Book~I, Tome~A of the series on Grothendieck's mathematics (\hex{\IAid}, 686 pages; also at \url{https://openmaths.org/research/grothendieck/i-a/}) treats local algebra,
schemes and their local-ring networks, henselian pairs, descent, infinitesimal lifting and divided powers, \'etale
cohomology and rings of integer-valued polynomials, after EGA~IV and Grothendieck's manuscripts. This companion gives
its principal new results with their proofs. Pierre Deligne's letter to Grothendieck of 17 October 1966 asks two
questions, and the tome answers both. For a homomorphism \(A\to B\) of Noetherian rings, an ideal \(\aI\) of \(A\), a
finite \(A\)-module \(N\) and a finite \(B\)-module \(M\), the quotient maps induce a pro-isomorphism from the
\(\aI\)-adic quotients of \(\Tor^A_p(N,M)\) to the system \(\Tor^A_p(N/\aI^rN,M)\) (this also follows from the Stacks
project, Tags 0GA5 and 0EGU). For a local ring \((A,\m,k)\), all
lifts of all triangular presentations of algebraic extensions of \(k\) are flat exactly when \(A_\pp\) is a field at
every prime \(\pp\ne\m\), and free exactly when \(\m\) is T-nilpotent. In an epimorphic extension, multiplication by
a free submodule can fail to preserve a finite intersection, so Proposition~2 and Theorem~3 of Finocchiaro and Spirito
need a flat extension; the tome proves the flat case. Five results first posted as papers of ours are summarized, among them the
pro-\(2\) Grothendieck--Teichm\"uller group, and the other new results of the tome are placed at their pages.
\end{abstract}

\section*{About Book I, Tome A and this companion}
\addcontentsline{toc}{section}{About Book I, Tome A and this companion}

The series \emph{The algebraic geometry of Alexander Grothendieck and its development} is a reference work on
Grothendieck's mathematics and on his manuscripts in the Montpellier archive, which it cites by cote and scan: each tome
states what a manuscript or a published source claims, proves what holds, corrects what does not, and carries the
mathematics to the present literature. Book~I, Tome~A, \emph{Through the Trenches of the Elements} \cite{IA}, was
written by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
``\IA, Theorem~\tn{theorem-deligne-tor} (p.~\tp{theorem-deligne-tor})'' is statement~\tn{theorem-deligne-tor} of the
tome at \hex{\IAid}, on its printed page~\tp{theorem-deligne-tor}. Five of its results were first posted as papers of
ours; Section~\ref{sec:papers} gives each with the idea of its proof. Human work is cited at the page.

\paragraph{How this was checked.} This companion was written by Claude Opus~5.5 (Anthropic) at effort max. The proofs
of Sections~\ref{sec:deligne} and~\ref{sec:fs} were checked against the tome step by step, and the example of
Section~\ref{sec:fs} was worked by hand; the statements of Sections~\ref{sec:papers}--\ref{sec:placed} were compared
with the tome, and those of Section~\ref{sec:papers} also with the papers' abstracts. Finocchiaro and Spirito's text,
Hua's paper and SGA~4 were read at the places cited.

\section{Deligne's letter of 17 October 1966}\label{sec:deligne}

Pierre Deligne's letter to Grothendieck of 17 October 1966 \cite{Deligne1966} asks for a comparison between \(\Tor\) and
completion, and states a problem on lifting the equations of an algebraic extension of the residue field of a local ring
to the ring itself. Book~I.A answers both in its first chapter: Theorems~\ref{thm:tor} and~\ref{thm:fields} below are
\IA, Theorems~\tn{theorem-deligne-tor} and~\tn{theorem-deligne-fields} (pp.~\tp{theorem-deligne-tor}
and~\tp{theorem-deligne-fields}). On scan~60 the letter also identifies the defect in the compactness argument of
EGA~\(0_{\mathrm{IV}}\), 19.3.12 \cite[pp.~85--86]{EGAIV1}, a proposition that Erratum~8 of EGA~IV\(_4\)
\cite[p.~347]{EGAIV4} withdraws. \IA, Theorem~\tn{theorem-deligne-artinian} (p.~\tp{theorem-deligne-artinian}) proves
its lifting assertion when the target is the inverse limit of its Artinian quotients and the ideal is closed and
nilpotent in each of them.

\paragraph{Pro-systems.} A system \(\{V_r\}_{r\ge1}\) of modules, with transition maps \(V_s\to V_r\) for \(s\ge r\), is
\emph{pro-zero} if for every \(r\) some transition \(V_s\to V_r\) is zero. A levelwise map of systems is a
\emph{pro-isomorphism} if its kernel and cokernel systems are pro-zero. In a short exact sequence of systems
\(0\to A_\bullet\to B_\bullet\to C_\bullet\to0\) whose outer terms are pro-zero, the middle one is pro-zero: if
\(A_s\to A_r\) and \(C_t\to C_s\) are zero, then \(B_t\to B_s\) lands in \(A_s\), and \(B_t\to B_r\) is zero.

\begin{theorem}[Deligne's completion comparison; \IA, Theorem~\tn{theorem-deligne-tor}]\label{thm:tor}
Let \(A\to B\) be a homomorphism of Noetherian rings, let \(\aI\subset A\) be an ideal, \(N\) a finite \(A\)-module and
\(M\) a finite \(B\)-module. For every \(p\ge0\) the quotient maps \(N\to N/\aI^rN\) induce a pro-isomorphism of
\(B\)-modules
\[
 \{\Tor^A_p(N,M)/\aI^r\Tor^A_p(N,M)\}_r\longrightarrow\{\Tor^A_p(N/\aI^rN,M)\}_r .
\]
In particular \(\varprojlim_r\Tor^A_p(N/\aI^rN,M)\) is the \(\aI\)-adic completion of \(\Tor^A_p(N,M)\).
\end{theorem}

The full comparison also follows from the Stacks project, by applying Tag~0GA5 first to \(N\) over \(A\) and then to a
finite truncation of \(N\otimes^{\mathbf L}_AM\) over \(B\), together with the homology comparison of Tag~0EGU
\cite{Stacks}; the proof given below is the tome's.

Here \(\Tor^A_p(N,M)\) is finite over \(B\), in general not over \(A\), and the comparison is one of systems
(Example~\ref{ex:transitions}).

For a sequence \(x=(x_1,\dots,x_d)\) in a ring \(R\) put \(I_r(x)=(x_1^r,\dots,x_d^r)\), and let \(K_r(H)\) be the
homological Koszul complex of \(x_1^r,\dots,x_d^r\) with coefficients in an \(R\)-module \(H\). The transition from
level \(s\) to level \(r\le s\) sends the basis vector \(e_i\) to \(x_i^{s-r}e_i\) and is the identity in degree zero.

\begin{lemma}[\IA, p.~\tp{theorem-deligne-tor}; the Koszul form of {\cite[Tags~0911 and~0921]{Stacks}}]\label{lem:koszul}
If \(R\) is Noetherian and \(H\) is a finite \(R\)-module, the systems \(\{H_i(K_r(H))\}_r\) are pro-zero for every
\(i>0\).
\end{lemma}

\begin{proof}
We induct on \(d\), the case \(d=0\) being empty. Put \(y=x_d\) and let \(C_r\) be the Koszul complex of
\(x_1^r,\dots,x_{d-1}^r\) on \(H\). Since \(K_r(H)\) is the cone of multiplication by \(y^r\) on \(C_r\), there are exact
sequences
\[
 0\to H_i(C_r)/y^rH_i(C_r)\to H_i(K_r(H))\to H_{i-1}(C_r)[y^r]\to0 ,
\]
where \([y^r]\) denotes the elements killed by \(y^r\); on the right-hand terms the transition from \(s\) to \(r\) is
that of \(C\) followed by multiplication by \(y^{s-r}\). By induction the left-hand systems are pro-zero for \(i\ge1\),
and the right-hand ones for \(i\ge2\). For \(i=1\) put \(Q_r=H_0(C_r)\), a finite module over the Noetherian ring
\(R\). The chain \(\ker(y^n\colon Q_r\to Q_r)\) stabilizes, say from \(n=c\) on. An element of \(Q_s[y^s]\) maps to an
element of \(Q_r\) killed by a power of \(y\), hence by \(y^c\); so its image under the transition, which multiplies by
\(y^{s-r}\), is zero once \(s\ge r+c\). The middle systems are then pro-zero, as remarked above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tor}]
For \(\aI=0\) there is nothing to prove. Otherwise choose generators \(x_1,\dots,x_d\) of \(\aI\) and write
\(I_r=I_r(x)\). Counting exponents gives \(\aI^{d(r-1)+1}\subset I_r\subset\aI^r\), so the systems indexed by the
\(I_r\) and by the \(\aI^r\) are pro-isomorphic, and it suffices to prove the theorem with \(I_r\) in place of
\(\aI^r\).

Choose a resolution \(F_\bullet\to N\) by finite free \(A\)-modules and put \(L=F_\bullet\otimes_AM\), a complex of
finite \(B\)-modules with \(H_j(L)=\Tor^A_j(N,M)\). We compute the homology of the total complex of
\(K_r(A)\otimes_AL\) in two ways.

First filter by the Koszul degree. As the terms of \(K_r(A)\) are free, the second page is
\(E^2_{ij}=H_i(K_r(H_j(L)))\): Koszul homology over \(B\), of the images of \(x_1^r,\dots,x_d^r\), with coefficients in
the finite \(B\)-module \(H_j(L)\). By Lemma~\ref{lem:koszul} over \(B\) the columns \(i>0\) are pro-zero, and so are
all their subquotients. Only the columns \(0\le i\le d\) occur, so the edge map
\[
 \{H_p(L)/I_rH_p(L)\}_r\longrightarrow\{H_p(K_r(A)\otimes_AL)\}_r
\]
has pro-zero kernel (the images of the differentials into column zero) and pro-zero cokernel (an iterated extension of
at most \(d\) pro-zero systems).

Next put \(T_r=K_r(A)\otimes_AF_\bullet\), a complex of finite free \(A\)-modules in nonnegative degrees; then
\(K_r(A)\otimes_AL=T_r\otimes_AM\). Choose a free resolution \(P_\bullet\to M\) over \(A\). The terms of \(T_r\) being
flat, the double complex \(T_r\otimes_AP_\bullet\) also computes \(H_*(T_r\otimes_AM)\), and filtering it by the degree
in \(P_\bullet\) gives \({}'E^2_{ij}=\Tor^A_i(H_j(T_r),M)\). Since \(F_\bullet\) resolves \(N\), one has
\(H_j(T_r)=H_j(K_r(N))\); it vanishes for \(j>d\), is pro-zero for \(0<j\le d\) by Lemma~\ref{lem:koszul} over \(A\),
and equals \(N/I_rN\) for \(j=0\). The functors \(\Tor^A_i(-,M)\) keep zero transitions zero. Hence the edge map
\[
 \{H_p(T_r\otimes_AM)\}_r\longrightarrow\{\Tor^A_p(N/I_rN,M)\}_r
\]
is a pro-isomorphism.

Both edge maps are natural in \(M\), hence \(B\)-linear (lift the action of an element of \(B\) to \(P_\bullet\) up to
homotopy). The composite of the first with the second is induced by \(F_\bullet\to T_r\to N/I_rN\), a map of complexes
over the quotient map \(N\to N/I_rN\); so it is the map of the theorem, which is therefore a pro-isomorphism. Taking
inverse limits gives the last assertion.
\end{proof}

\begin{corollary}[\IA, Corollary~\tn{cor:deligne-direct-prozero}, p.~\tp{cor:deligne-direct-prozero}]\label{cor:prozero}
Let \(A\to B\) be a homomorphism of Noetherian rings, \(\aI\subset A\) an ideal and \(M\) a finite \(B\)-module. For
every \(p>0\) and \(r\ge1\) there is \(s\ge r\) such that the map \(\Tor^A_p(A/\aI^s,M)\to\Tor^A_p(A/\aI^r,M)\) induced
by the quotient map is zero.
\end{corollary}

\begin{proof}
Take \(N=A\) in Theorem~\ref{thm:tor}: for \(p>0\) the source system is zero, so the target system is pro-zero. The
corollary also follows from the comparison of systems in \cite[Remark~51.21.9, Tag~0GA5]{Stacks}.
\end{proof}

\begin{example}[\IA, p.~\tp{cor:deligne-direct-prozero}]\label{ex:transitions}
Let \(A=B=k[t]\), \(\aI=(t)\) and \(M=k=A/(t)\). Each group \(\Tor^A_1(A/(t^r),k)\) is \(k\), but for \(s>r\) the
transition is multiplication by \(t^{s-r}\) in degree one of the resolution \(0\to A\xrightarrow{t^r}A\), hence zero
after tensoring with \(k\). So the comparison of Theorem~\ref{thm:tor} need not be an isomorphism at any level.
Finiteness of \(M\) is needed as well: for \(M=\bigoplus_{j\ge1}A/(t^j)\), the transition from \(s\) to \(r\) sends the
generator of the summand \(\Tor^A_1(A/(t^s),A/(t^s))=A/(t^s)\) to \(t^{s-r}\ne0\), for every \(s\ge r\).
\end{example}

\paragraph{Lifting the equations of a residue field extension.}
A \emph{triangular presentation} of an algebraic field extension \(K/k\) is a well-ordered family of generators
\((u_\alpha)_{\alpha<\lambda}\), each algebraic over its predecessors, together with the monic minimal polynomial
\(g_\alpha\) of each \(u_\alpha\) over \(k[u_\beta:\beta<\alpha]\), written with coefficients that are polynomials in
the earlier variables \(T_\beta\); a generator lying in the field of its predecessors is allowed. An ideal is
\emph{nil} if its elements are nilpotent, and \emph{T-nilpotent} if for every sequence \(a_1,a_2,\dots\) of its elements
some product \(a_1\cdots a_j\) is zero.

\begin{theorem}[Lifting residue-field equations; \IA, Theorem~\tn{theorem-deligne-fields}]\label{thm:fields}
Every algebraic extension \(K/k\) has a triangular presentation. Let \((A,\m)\) be a local ring with \(A/\m\cong k\),
and lift each \(g_\alpha\) arbitrarily to \(f_\alpha\in A[T_\beta:\beta<\lambda]\); a lift may involve variables of any
index.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item All such lifted algebras \(A[T_\beta:\beta<\lambda]/(f_\alpha)\), for all triangular presentations of all
algebraic extensions of \(k\), are flat over \(A\) if and only if \(A_\pp\) is a field for every prime \(\pp\ne\m\). For
the necessity it suffices to test the presentation \(k=k[X,Y]/(X,Y)\).
\item If \(\m\) is nil, the quotient of the full polynomial ring by every finite set of lifted equations is free
over \(A\), with the reduced monomials as a basis.
\item All the lifted algebras are free over \(A\) if and only if \(\m\) is T-nilpotent. It suffices to test the lifts
of the presentation of \(k\) by the equations \(T_i=0\), \(i\ge1\).
\end{enumerate}
\end{theorem}

In particular every lift of every triangular presentation is a free module over an Artinian local ring (\IA,
Theorem~\tn{c5agbasic28:590}, p.~\tp{c5agbasic28:590}); this is the lifting problem of Deligne's letter.

\begin{proof}
\emph{Presentation.} Well-order a set of generators of \(K/k\). The ring generated over \(k\) by any set of them is a
field, since each of its elements lies in a finite-dimensional subalgebra generated by finitely many of them. So the
minimal polynomial \(g_\alpha\) of \(u_\alpha\) over \(k[u_\beta:\beta<\alpha]\) exists, with coefficients represented by
polynomials in the earlier variables, and transfinite induction identifies the quotient at stage \(\alpha\) with
\(k[u_\beta:\beta<\alpha]\): successor stages divide by a monic polynomial, and at a limit stage every element and every
relation involves finitely many variables.

\emph{Flatness when every \(A_\pp\), \(\pp\ne\m\), is a field.} Fix a finite set \(S\) of indices and a finite set \(W\)
of variables containing the \(T_\alpha\), \(\alpha\in S\), and all variables of the \(g_\alpha\) and \(f_\alpha\) for
\(\alpha\in S\). Put \(P=A[T_\beta:\beta\in W]\) and \(Q=P/(f_\alpha:\alpha\in S)\); the corresponding quotient of the
full polynomial ring is a polynomial ring over \(Q\). Let \(\qq\) be a prime of \(P\) containing the \(f_\alpha\), over
the prime \(\pp\) of \(A\). If \(\pp\ne\m\), then \(Q_\qq\) is a module over the field \(A_\pp\), hence flat over
\(A\). If \(\pp=\m\), then \(A\to P_\qq\) is flat, local and essentially of finite presentation, and in the closed fibre
the reductions \(g_\alpha\), taken in increasing order of \(\alpha\) with the other variables of \(W\) as coefficients,
are monic in their own variables; so they form a regular sequence in \(k[T_\beta:\beta\in W]\) and in its localization at
\(\qq\). The fibrewise criterion for regular sequences \cite[Tag~0470]{Stacks} makes \(Q_\qq\) flat over \(A\). The
lifted algebra is the filtered colimit of these quotients, hence flat.

\emph{Necessity.} For \(a,b\in\m\) lift the equations \(X=0\), \(Y=0\) of \(k/k\) to \(X(1+aX)\) and \(Y(1+aX)+bX\). The
ideals \((X)\) and \((1+aX)\) are comaximal, and the Chinese remainder theorem gives
\[
 A[X,Y]/\bigl(X(1+aX),\,Y(1+aX)+bX\bigr)\;\cong\;A\times\bigl(A[1/a]/bA[1/a]\bigr)[Y]:
\]
on the first factor \(X=Y=0\), and on the second \(a\) is invertible and \(X=-1/a\). If this algebra is flat over
\(A\), so is its direct summand \(A[1/a]/bA[1/a]\). Let \(\pp\ne\m\) and choose \(a\in\m\setminus\pp\). For \(b\in\pp\)
the \(A_\pp\)-module \(A_\pp/bA_\pp\) is then flat, so tensoring \(bA_\pp\hookrightarrow A_\pp\) with it gives
\(bA_\pp/b^2A_\pp=0\), and Nakayama's lemma gives \(bA_\pp=0\). Hence \(\pp A_\pp=0\) and \(A_\pp\) is a field.

\emph{Bases when \(\m\) is nil.} For \(\alpha\in S\) choose monic triangular lifts \(h_\alpha\) of the \(g_\alpha\), and
let \(D\) be the ideal generated by the finitely many coefficients of the \(f_\alpha-h_\alpha\). These lie in \(\m\),
so they are nilpotent and \(D^c=0\) for some \(c\). Put \(Q_S=P/(f_\alpha:\alpha\in S)\); modulo \(D\) the equations are
the \(h_\alpha\). Treat the variables of \(W\) with index outside \(S\) as coefficients and adjoin the others in
increasing order. Each \(h_\alpha\) is monic in \(T_\alpha\) with coefficients in the earlier variables, so division
shows that \(Q_S/DQ_S\) is free over \(A/D\) on the reduced monomials (of \(T_\alpha\)-degree less than
\(\deg g_\alpha\) for \(\alpha\in S\)), and that the \(h_\alpha\), in increasing order, form a regular sequence on
\(V[T_\beta:\beta\in W]\) for every \(A/D\)-module \(V\). Hence the Koszul complex \(K(f_\alpha:\alpha\in S)\otimes_AV\) is
exact in positive degrees for every \(A/D\)-module \(V\), and, by the finite filtration \(D^iV\), for every \(A\)-module
\(V\). So this Koszul complex resolves \(Q_S\), and \(\Tor^A_{i}(Q_S,V)=0\) for all \(i>0\) and all \(V\): \(Q_S\) is
flat. Lifting the reduced monomials gives a map \(F\to Q_S\) from a free module which is an isomorphism modulo \(D\). Its
cokernel \(C\) satisfies \(C=DC\), hence \(C=D^cC=0\); as \(Q_S\) is flat, its kernel \(K\) satisfies \(K=DK\), hence
\(K=0\).

\emph{Freeness when \(\m\) is T-nilpotent.} Then \(\m\) is nil, hence the only prime of \(A\), and the lifted
algebras are flat by the first part. Every flat \(A\)-module is projective by Bass's Theorem~P \cite{Bass1960}, and
projective modules over a local ring are free \cite[Tag~0593]{Stacks}.

\emph{Necessity of T-nilpotence.} Suppose that \(a_1,a_2,\dots\in\m\) have all their products \(a_1\cdots a_j\) nonzero.
Lift the equations \(T_i=0\) of \(k/k\) to \(T_i-a_iT_{i+1}\). Eliminating variables shows that the lifted algebra \(S\)
is the colimit of \(A[X_1]\to A[X_2]\to\cdots\), \(X_j\mapsto a_jX_{j+1}\); it is flat. The augmentation \(S\to A\)
(all \(T_i\mapsto0\)) has nonzero kernel, since \(X_1\) maps to \((a_1\cdots a_j)X_{j+1}\ne0\) at every stage, while
\(S/\m S=k\). If \(S\) were free it would be free of rank one, \(1\) would be a unit multiple of a basis element, and
\(S=A\cdot1\) would map isomorphically onto \(A\): a contradiction.
\end{proof}

The tome also gives an explicit flat but nonfree lift over the nil, non-T-nilpotent ring
\(k[a_1,a_2,\dots]/(a_i^2:i\ge1)\), and a nonflat lift of the two equations \(X=Y=0\) over \(k[s,t]_{(s,t)}\)
(\IA, pp.~\tp{theorem-deligne-fields}--\tp{c5agbasic28:590}).

\section{Products and intersections in epimorphic extensions}\label{sec:fs}

An injective homomorphism of commutative rings \(A\hookrightarrow D\) is an epimorphism of rings exactly when the
multiplication \(D\otimes_AD\to D\) is an isomorphism; localizations are the basic examples. For \(A\)-submodules
\(I,G\) of \(D\) write \(IG\) for the \(A\)-submodule generated by the products. Finocchiaro and Spirito
\cite[Proposition~2]{FS} state that for every epimorphic extension \(A\subseteq D\), every \(A\)-flat submodule \(I\) of
\(D\) and all \(A\)-submodules \(G_1,\dots,G_n\) of \(D\),
\[
 I(G_1\cap\cdots\cap G_n)=IG_1\cap\cdots\cap IG_n .
\]
The inclusion from left to right always holds. The equality holds when \(D\) is flat over \(A\), but not in general
(\IA, Example~\tn{c2scalar:intersection-counterexample} and Proposition~\tn{c2scalar:intersection-corrected},
p.~\tp{c2scalar:intersection-counterexample}).

\begin{example}[\IA, Example~\tn{c2scalar:intersection-counterexample}]\label{ex:fs}
Let \(p\) be a prime, \(A=\Z\) and \(D=\QQ\times\FF_p\), with \(A\) embedded diagonally, and put \(I=\Z(1,0)\),
\(G_1=\{(n,\bar n):n\in\Z\}\) (the image of \(A\)) and \(G_2=I\). Then \(A\hookrightarrow D\) is an epimorphism and \(I\)
is free of rank one over \(A\), but
\[
 I(G_1\cap G_2)=p\Z(1,0)\ne\Z(1,0)=IG_1\cap IG_2 .
\]
\end{example}

\begin{proof}
Since \(\QQ\otimes_\Z\FF_p=0\), one has \(D\otimes_\Z D\cong(\QQ\otimes_\Z\QQ)\times(\FF_p\otimes_\Z\FF_p)\cong\QQ\times\FF_p\),
and this isomorphism is the multiplication map; so \(A\to D\) is an epimorphism. The element \((n,\bar n)\) lies in
\(G_2=\Z(1,0)\) exactly when \(\bar n=0\), that is, when \(p\mid n\); hence \(G_1\cap G_2=p\Z(1,0)\), and
\(I(G_1\cap G_2)=p\Z(1,0)\) because \((1,0)^2=(1,0)\). On the other hand \((1,0)(n,\bar n)=(n,0)\), so
\(IG_1=\Z(1,0)=IG_2\).
\end{proof}

The proof in \cite{FS} identifies \(I\otimes_AG\) with its image in \(D\otimes_AD\). Here \(I\otimes_AD\cong D\), but its
map to \(D\otimes_AD\cong D\) is multiplication by \((1,0)\): it kills \((1,0)\otimes(0,1)\), and flatness of \(I\) does
not make it injective. Under the following hypothesis the formula holds.

\begin{proposition}[\IA, Proposition~\tn{c2scalar:intersection-corrected}, p.~\tp{c2scalar:intersection-corrected}]\label{prop:fs}
Let \(A\hookrightarrow D\) be a flat epimorphism of commutative rings and \(I\subset D\) an \(A\)-flat submodule. Then
\(I(G_1\cap\cdots\cap G_n)=IG_1\cap\cdots\cap IG_n\) for all \(A\)-submodules \(G_1,\dots,G_n\) of \(D\), \(n\ge1\). More
generally, flatness of \(D\) may be replaced by injectivity of the natural map \(I\otimes_AD\to D\otimes_AD\).
\end{proposition}

\begin{proof}
It suffices to treat two submodules and to induct. Tensoring the exact sequence
\(0\to G_1\cap G_2\to G_1\oplus G_2\to D\), \((g_1,g_2)\mapsto g_1-g_2\), with the flat module \(I\) shows that
\(I\otimes_A(G_1\cap G_2)\) is the intersection of the submodules \(I\otimes_AG_1\) and \(I\otimes_AG_2\) of
\(I\otimes_AD\). If \(D\) is flat, tensoring \(I\hookrightarrow D\) with \(D\) gives an injection
\(I\otimes_AD\hookrightarrow D\otimes_AD\). Composed with the multiplication isomorphism \(D\otimes_AD\cong D\), this
injection maps \(I\otimes_A(G_1\cap G_2)\) onto \(I(G_1\cap G_2)\) and \(I\otimes_AG_i\) onto \(IG_i\). An injective map
preserves intersections of submodules, which gives the formula; the argument used flatness of \(D\) only through the
injectivity of \(I\otimes_AD\to D\otimes_AD\).
\end{proof}

Their Theorem~3 \cite[p.~4]{FS}, which states the formula for every compact family of submodules, fails for the same
example, since the family \(\{G_1,G_2\}\) is finite. The applications in their paper (Corollaries~5--9, among them a
proof of a conjecture of Glaz and Vasconcelos, and Proposition~11) are made for flat extensions, such as a domain inside
its field of fractions, where Proposition~\ref{prop:fs} applies; they stand. The arguments of Book~I.A that use the formula assume a flat coefficient algebra or an explicit
annihilator factorization, and do not rest on the general form.

\section{Results first posted as papers of ours}\label{sec:papers}

\paragraph{Integer-valued polynomials over a Noetherian domain.} For a domain \(D\) with fraction field \(K\) put
\(\Int(D)=\{f\in K[X]:f(D)\subseteq D\}\). For a Noetherian domain \(D\) the following are equivalent: \(\Int(D)\) is
flat over \(D\); it is projective; it is free of countably infinite rank; and at every maximal ideal \(\m\) with finite
residue field, the completion of \(D_\m\) is a domain if \(\operatorname{ht}\m=1\), and
\(\operatorname{depth}D_\m\ge2\) if \(\operatorname{ht}\m\ge2\). When the normalization of \(D\) is finite, the
height-one condition says that exactly one prime of the normalization lies over \(\m\) (\IA,
Theorem~\tn{c6int:classification}, p.~\tp{c6int:classification}). For the cusps \(\FF_2[[t^2,t^3]]\) and
\(\FF_2+t\FF_4[[t]]\) the completion is a domain, so \(\Int\) is free (Corollary~\tn{c6int:analytic-free},
p.~\tp{c6int:analytic-free}); this disproves Conjectures~2.10, 2.15 and~2.17 of Elliott \cite[pp.~11--12]{Elliott2011},
which predicted non-flatness there. Elliott later announced freeness in the cusp example, without a proof
\cite{Elliott2013}. For an order \(D=\Z+f\mathcal O\) in a quadratic field, \(\Int(D)\) is free if and only if no prime
dividing \(f\) splits, and otherwise it is not flat (Corollary~\tn{c6int:quadratic-orders},
p.~\tp{c6int:quadratic-orders}). Idea of proof: over a Noetherian domain integer-valued polynomials commute with
localization \cite[Proposition~3.6(d)]{Spirito2023}, so flatness is local; at an infinite residue field
\(\Int(D_\m)=D_\m[X]\), and at a finite one the completion and depth conditions are exactly the local criteria. Globally,
the modules of polynomials of bounded degree are finitely presented and the local splittings make \(\Int(D)\)
Mittag--Leffler, hence projective \cite[Tag~059X]{Stacks}; Bass's theorem on big projective modules
\cite[Theorem~3.1 and Corollary~3.2]{Bass1963} then makes it free. First posted as \hex{2611.00937}, which also proves the
relative tensor comparison of \IA, Theorem~\tn{c2scalar:full-relative-comparison}
(p.~\tp{c2scalar:full-relative-comparison}), completing the scalar-injectivity step in Hua's Th\'eor\`eme~35.6
\cite[\S35, pp.~177--178]{Hua}.

\paragraph{Natural modules have finite order over any base.} Let \(S\) be a scheme and \(d\ge1\). A natural
quasi-coherent module on smooth \(S\)-schemes of relative dimension \(d\) whose dilation weights lie in an interval
\([a,b]\) has order at most \(b-a+1\) on pointed germs: it is the module associated to a representation of the group
\(G_{b-a+1}\) of \((b-a+1)\)-jets of coordinate changes. This holds after every base change and for modules of infinite
rank; for each \(m\ge1\) there is a natural vector bundle on relative curves of exact order \(m\), with weights
\(1,\dots,m\), so the bound is attained (\IA,
Theorem~\tn{theorem-natural-module-weight}, p.~\tp{theorem-natural-module-weight}). Cliff proved the bound for
finite-dimensional representations over an algebraically closed field of characteristic zero
\cite[Theorem~5.2.1 and Proposition~7.2.5]{Cliff}. At a fixed order \(n\), natural bundles with affine finitely presented
values are equivalent to affine finitely presented \(S\)-schemes with an action of \(G_n\)
(Theorem~\tn{theorem-fixed-order-natural-bundles}, p.~\tp{theorem-fixed-order-natural-bundles}), which answers the
fixed-order question of unsigned notes in Grothendieck's archive; formally local bundles have finite order locally on
\(S\) (Theorem~\tn{theorem-formal-locality-finite-order}). Idea of proof: translation by the universal point trivializes
the value on affine space; applying the natural bundle to a universal truncated coordinate change, which is \'etale near
the zero section, gives the action, and pointed locality proves the group law over \(G_n\times_SG_n\); effective descent
glues the fibre models. First posted as \hex{2611.01483}.

\paragraph{The pro-\(2\) Grothendieck--Teichm\"uller group.} Drinfeld's pro-\(\ell\) Grothendieck--Teichm\"uller group
\(\mathrm{GT}_\ell\) \cite{Drinfeld1991} acts on the free pro-\(\ell\) group of rank two, and
\(\Gal(\overline{\QQ}/\QQ)\) maps to it through the pro-\(\ell\) fundamental group of
\(\mathbb P^1\setminus\{0,1,\infty\}\). For \(\ell=2\) the tome determines it: \(\mathrm{GT}_2\) is the free pro-\(2\)
product of the group of order two generated by \(c=(-1,1)\), the image of complex conjugation, and a copy of \(\Z_2\)
generated by any element \(h\) whose multiplier is \(\equiv5\pmod8\); the kernel of the multiplier is free pro-\(2\) on
elements \(z_3,z_5,z_7,\dots\), with \(z_j\) of Magnus leading weight \(j\) (\IA, Theorem~\tn{c5agbasic32:646},
p.~\tp{c5agbasic32:646}). The Galois action induces an isomorphism \(\Gal(\QQ(2)/\QQ)\cong\mathrm{GT}_2\), where
\(\QQ(2)\) is the maximal pro-\(2\) extension of \(\QQ\) unramified outside \(2\) and \(\infty\)
(Theorem~\tn{c5agbasic32:647}, p.~\tp{c5agbasic32:647}); so the question of Anderson and Ihara
\cite{AndersonIhara1988} on the field cut out by the pro-\(\ell\) action has the answer yes for \(\ell=2\). Idea of
proof: the leading terms of the multiplier kernel lie in integral lattices whose reductions modulo \(2\) embed in a
characteristic-two Grothendieck--Teichm\"uller Lie algebra, free under the Ihara bracket by Willwacher's theorem
\cite[Theorem~1.3]{Willwacher2026}; commutators such as \(z_3=[c,h]\) lift its generators, and the pro-\(2\) Frattini
criterion makes them free generators of the kernel. Tame specialization at the odd primes makes the Galois action
unramified outside \(2\); as the quadratic subfields of \(\QQ(2)\) are \(\QQ(\sqrt{-1})\), \(\QQ(\sqrt2)\) and
\(\QQ(\sqrt{-2})\), complex conjugation and an element with multiplier \(5\) generate \(\Gal(\QQ(2)/\QQ)\), and the
composite \(C_2*\Z_2\to\Gal(\QQ(2)/\QQ)\to\mathrm{GT}_2\) is the isomorphism of the first theorem. That
\(\Gal(\QQ(2)/\QQ)\) is such a free product is Markshaytis's theorem \cite{Markshaytis1963}; the proof does not use it.
First posted as \hex{2612.00260}.

\paragraph{Grothendieck's henselian comparison question.} Remarque~6.13 of SGA~4, Expos\'e~XII \cite{SGA4},
asks whether a closed immersion \(Z\hookrightarrow X\) along which the sections of every \'etale sheaf
restrict bijectively (condition \((H_0)\)) also restricts torsion \'etale cohomology isomorphically. Book~I.A answers yes
when \(X\) is separated of finite type over a Noetherian ring \(A\) and \(Z=X\times_AA/I\) for an ideal \(I\): then
\(\Gamma_{\mathrm{et}}(X,E)\simeq\Gamma_{\mathrm{et}}(Z,i^{-1}E)\) for every torsion sheaf of spaces \(E\), so
\(H^q(X,\mathcal F)\cong H^q(Z,i^{-1}\mathcal F)\) for every torsion abelian sheaf, and for henselian \((A,I)\) the
hypothesis says that every closed point of \(X\) lies in \(Z\) (\IA, Theorem~\tn{theorem-noetherian-henselian-comparison},
p.~\tp{theorem-noetherian-henselian-comparison}). In general the answer is no: there are a normal integral quasi-compact
quasi-separated scheme \(X\), nonseparated and non-Noetherian, and a principal Cartier divisor \(Z\) satisfying
\((H_0)\), with \(\pi_1^{\mathrm{et}}(X)=1\) while \(\pi_1^{\mathrm{et}}(Z)\) maps split-surjectively onto
\(\widehat\Z\) (Theorem~\tn{theorem-torsion-comparison-counterexample}, p.~\tp{theorem-torsion-comparison-counterexample}).
Idea of proof: under \((H_0)\) the reduced closure of \(X\setminus Z\) is proper over the henselization of \((A,I)\),
and the comparison is then the nonabelian base change theorem of Haine, Holzschuh and Wolf for henselian pairs
\cite[Corollary~2.34]{HHW}, applied to Eilenberg--MacLane sheaves; the counterexample glues two copies of Nagata's
corrected example \cite{Nagata1952,Nagata1955} along a principal affine open. First posted as \hex{2612.00026}.

\paragraph{The obstruction in Grothendieck's local Hurewicz criterion.} In SGA~2, Expos\'e~XIII, \S6, Conjecture~A
\cite{SGA2}, Grothendieck asked whether the homotopical depth of \(X\) along a closed subset \(Y\) is detected by the
simple connectivity of the local complements and the vanishing of the integral local cohomology stalks below the given
degree; Hamm and L\^e D\~ung Tr\'ang refuted this and proved a corrected form \cite{HL}. For a combinatorially locally
finite polyhedral pair \((X,Y)\) and \(n\ge3\), write \(A^i_x=\mathcal H^i_Y(\Z_X)_x\) and
\(P^i_x=\pi^Y_i(X,x)\) for the local homotopy groups. Then \(\hd_Y(X)\ge n\) if and only if, at every \(x\in Y\),
\(P^2_x=0\), \(A^i_x=0\) for \(i<n\), and \(A^n_x\) is torsion-free; when \(n\ge4\) and the first two conditions hold,
the remaining group \(P^{n-1}_x\) is finite and its character dual is the torsion of \(A^n_x\) (\IA,
Theorem~\tn{thm-vsd-pair}, p.~\tp{thm-vsd-pair}). For the hypersurface \(z_1^2+z_2^3+\cdots+z_N^3=0\) in
\(\mathbf C^N\), \(N\ge4\), at the origin, \(A^i_0=0\) for \(i<N\) but \(A^N_0\cong P^{N-1}_0\cong(\Z/2)^{a_N}\) with
\(a_N=(2^{N-1}+2(-1)^{N-1})/3\), and the homotopical depth is exactly \(N-1\) (Theorem~\tn{thm-vsd-brieskorn}). Idea of
proof: near a point of an open simplex the pair is a cone on the link \(L\), local depth at least \(n\) means that
\(L\) is nonempty and \((n-2)\)-connected, and the local cohomology stalks are the shifted reduced cohomology of
\(L\); the Hurewicz theorem and universal coefficients turn the connectivity into the three conditions. For the
hypersurface the cohomology of the link is the cokernel of \(1-h\), where \(h\) is the integral monodromy of the
Milnor fibre. First posted as
\hex{2611.01476}.

\section{Morphisms recovered from their local-ring networks}\label{sec:networks}

In \emph{R\'eseaux d'anneaux locaux} \cite{GrothCote42} Grothendieck proposes to recover a morphism of schemes from its
\emph{network}: the map of points, which respects specialization, together with the compatible local homomorphisms
\(\mathcal O_{Y,\phi(x)}\to\mathcal O_{X,x}\), over a base \(S\). For separated targets the corrected statement is
Hua's: if \(S\) is locally Noetherian and \(X\), \(Y\) are locally of finite type over \(S\) with \(Y\) separated, then
\(S\)-morphisms \(X\to Y\) correspond bijectively to homomorphisms of networks \cite[\S32, p.~157]{Hua}; his remark on
p.~158 records a Lean proof under slightly weaker hypotheses, with \(X\) locally Noetherian and \(Y\) locally of finite
type and separated over an arbitrary \(S\). Book~I.A gives the criterion with no separation or
finiteness condition on the target.

\begin{theorem}[\IA, Theorem~\tn{thm:network-reconstruction}, p.~\tp{thm:network-reconstruction}]\label{thm:networks}
Let \(S\) be a scheme and let \(X\) be an \(S\)-scheme that is locally Noetherian, or reduced with locally Noetherian
underlying space. For any \(S\)-scheme \(Y\), a network \(X\to Y\) is induced by a unique \(S\)-morphism if and only if
its point map locally has image in a finite union of affine open subsets of \(Y\). The condition holds for every network
if each point closure in \(Y\) is quasi-compact, in particular if \(Y\) is quasi-compact.
\end{theorem}

Two examples mark the limits (\IA, Theorems~\tn{thm:network-failure} and~\tn{thm:network-uniqueness-failure},
pp.~\tp{thm:network-failure}--\tp{thm:network-uniqueness-failure}). Over an infinite algebraically closed field \(k\),
glue a chart \(U_*=\Spec k[t]\) to a chart \(U_a=\Spec k[t]\) along \(D(t-a)\) for each \(a\in k\), and \(U_a\) to
\(U_b\) along \(D((t-a)(t-b))\): the
resulting scheme \(Y\) is locally Noetherian and locally of finite type but neither separated nor quasi-compact, and it
receives a network from the affine line whose point map is not continuous, so that it comes from no morphism. On the
affine line with doubled origin, the two chart maps agree at the generic point and differ at the origin, so agreement at
the generic point does not force equality. By the affine-line test (Theorem~\tn{thm:network-source},
p.~\tp{thm:network-source}), a source with locally Noetherian underlying space has the conclusion of
Theorem~\ref{thm:networks} exactly when every network from an open subset to \(\mathbf A^1_{\Z}\) is a morphism.

\section{The other new results}\label{sec:placed}

The remaining results that Book~I.A lists as new, each in a sentence.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Frobenius.} A one-dimensional Noetherian domain of characteristic \(p\) whose absolute Frobenius is flat
exactly at the generic point, a locus that is not open (\IA, Theorem~\tn{c5agbasic29:603}, p.~\tp{c5agbasic29:603}).
\item \emph{Finite presentation over towers.} Compatible modules over a countable tower of surjections
\(A=\varprojlim A_n\) come from one finitely presented \(A\)-module exactly when they have presentations of bounded size,
the matrices at different levels being unrelated (Theorem~\tn{theorem-uniform-adic-presentations},
p.~\tp{theorem-uniform-adic-presentations}); for an adic tower, exactly when the relation module is the closure of a
finitely generated submodule (Proposition~\tn{proposition-d11-dense-relations},
p.~\tp{proposition-d11-dense-relations}).
\item \emph{Finite projective limits.} Along surjections with locally nilpotent kernels, a compatible system of finite
flat modules whose first term is finite projective has a finite projective limit that recovers each term
(Theorem~\tn{c2projlim:main}, p.~\tp{c2projlim:main}).
\item \emph{Cohomological dimension of affine schemes.} Grothendieck's suggestion in cote~31 \cite[scan~85]{GrothCote31}
that \(\cd_\ell(T)\le\cd_\ell(\operatorname{Frac}T)\) for an integral affine Noetherian scheme \(T\) on which \(\ell\) is
invertible fails: the real cone \(x^2+y^2+z^2=0\) is Artin's counterexample \cite[Expos\'e~X, Exemple~4.5]{SGA4}, and the
Nagata construction with Gabber's calculation, in Orgogozo's form \cite[\S\S1--2]{Orgogozo}, also defeats the proposed
equality with a pointwise supremum; the tome checks both against the manuscript (Propositions~\tn{c4agbasic24:530}
and~\tn{c4agbasic25:547}, pp.~\tp{c4agbasic24:530} and~\tp{c4agbasic25:547}). Its own example is an excellent Dedekind
domain of characteristic zero whose fraction field has \(\cd_2=1\) while every nonempty affine open has \(\cd_2=2\)
(Theorem~\tn{c4agbasic24:520}, p.~\tp{c4agbasic24:520}).
\item \emph{Meromorphic functions.} The stalks \(\mathcal K_{X,x}\) with \(\mathcal O_{X,x}=A\) are exactly the
localizations of \(A\) at sets of regular elements (Theorem~\tn{thm:meromorphic-realization},
p.~\tp{thm:meromorphic-realization}); on \(\Spec R\) all of them are total rings of fractions if and only if every
principal annihilator has closed support (Theorem~\tn{thm:meromorphic-support}).
\item \emph{Power series.} For fields \(k\subset K\) of characteristic zero, \(\Omega_{K[[t_1,\dots,t_n]]/k}\) is not
projective (Theorem~\tn{theorem-characteristic-zero-power-series-obstruction},
p.~\tp{theorem-characteristic-zero-power-series-obstruction}); in characteristic \(p\), \(K[[t_1,\dots,t_n]]\) is
formally smooth over \(k\) if and only if \(K/k\) is separable and \([K:K^p]<\infty\), a relative form of Tanimoto's
criterion \cite{Tanimoto1984} (Theorem~\tn{theorem-positive-characteristic-power-series-criterion}).
\item \emph{Lifting.} Complete formally smooth Noetherian algebras lift along an arbitrary ideal of a Noetherian ring,
uniquely up to marked isomorphism (Theorem~\tn{c6cohen:arbitrary-ideal}, p.~\tp{c6cohen:arbitrary-ideal}).
\item \emph{Derived and topos-theoretic constructions.} The derived left adjoint \(Lu_!\) on the second total topos
(Theorem~\tn{thm:c2q27:derived-lower-shriek}, p.~\tp{thm:c2q27:derived-lower-shriek}); the comparison, under flatness
hypotheses, of the divided powers of \(I/I^2\) with the graded absolute divided-power envelope in any Grothendieck topos
(Theorem~\tn{c2pd:absolute-topos}); the bound \(r(p-1)\) for finite detection of divided-power base compatibility,
sharp in every positive characteristic (Theorem~\tn{c2pdaux:sharp}); the essential images of the nerve functors
(Theorem~\tn{fresh-abd-theorem-images}); and \(H^*(BG,\mathcal O)\cong A\times_kH^*(BH,\mathcal O)\) for the pinched
group \(G=\Spec(A\times_kR)\) (Theorem~\tn{c5agbasic33:687}, p.~\tp{c5agbasic33:687}), with the additive example over
\(\FF_p[t]\) (Corollary~\tn{c6diag:alpha-pinched}).
\item \emph{Inertia; integer-valued polynomials over a field.} For a valuation ring of \(K(t)\) dominating a discrete
valuation ring with fraction field \(K\), the image of inertia need not have finite index, but the Gauss valuation always
gives a surjection of inertia groups (Proposition~\tn{prop:valuation-inertia-repair},
p.~\tp{prop:valuation-inertia-repair}). For a field \(k\) and a nonzero \(k\)-algebra \(C\), the inclusion of \(k[X]\)
in \(\{f\in C[X]:f(k)\subseteq k\}\) is compatible with a biring structure exactly when \(k\) is infinite, or \(C=k\), or
\(k\) is finite of characteristic two and \(C\cong k[\epsilon]/(\epsilon^2)\) (Theorem~\tn{c2intfield:classification},
p.~\tp{c2intfield:classification}).
\end{itemize}

\end{document}